\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}

\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cW}{\mathcal W}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\slow}{\mathrm{slow}}
\newcommand{\low}{\mathrm{low}}

\title[Transverse stiffness forces low-energy charge motion]{Transverse stiffness forces\\ low-energy charge motion}
\author{Chris Ozols}
\date{January 4, 2027}

\begin{document}

\begin{abstract}
We consider quantum systems of charges on periodic cubic lattices of dimension $d\ge2$ at temperature zero. The Hamiltonian is a sum of bounded finite-range terms that depend on a static classical vector potential in a gauge covariant way, with bounded first and second derivatives. The site charges are bounded and commute, the total charge is conserved, and the ground state of each finite box is unique. Suppose that, for every long transverse wave of the potential with nonzero wave vector and every complex unit polarization, the curvatures of the ground energy per site along the real and the imaginary part of the wave add up to at least $\kappa>0$, uniformly in the side $L$ of the box. We prove that then, for every $0<\delta<1$ and every small nonzero wave vector $p$, the part of the first energy moment of the density response at excitation energies in $(0,C_\delta|p|]$, averaged over $p$ and $-p$, is at least $(1-\delta)(\kappa/2)|p|^2$. For small $p$ the static structure factor is at least $c|p|$. There are at least $b(L\varepsilon)^d$ independent excited eigenstates with unchanged total charge and excitation energy at most $\varepsilon$, for $a/L\le\varepsilon\le\varepsilon_1$. The variance of the charge in a cube of side $m$, averaged over its positions, is at least $b\,m^{d-1}\log m$ for $m_0\le m\le L/2$. The constants depend only on $d$, $\kappa$, the largest admitted wave number, the range of the terms, their number per site and the bound on the terms, their derivatives and the charges; $C_\delta$ and its range of $p$ also on $\delta$. We assume no translation symmetry, sound mode, broken symmetry or order parameter. The hypotheses hold for a published three-dimensional lattice model of electrons in which every fixed change of their number costs at least one unit of energy in all large boxes. Long-range forces are not covered. The theorems have been proved in Lean~4. The question and the proofs were found by AI systems, see Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{Question and answer}
Suppose that a quantum system of charges on a lattice resists every long transverse wave of the magnetic vector potential. We ask whether a fixed share of its density response must then lie at low energy, and how many low-energy states there must be without a change of the charge. Under the conditions of the abstract, Theorem~\ref{thm:main} gives this answer: for every $0<\delta<1$ and every small wave vector $p\ne0$, the part of the first energy moment of the density response at energies of at most $C_\delta|p|$, averaged over $p$ and $-p$, is at least $(1-\delta)(\kappa/2)|p|^2$. This is a fixed share, since the whole is at most $C|p|^2$. The theorem also gives at least $b(L\eps)^d$ independent excited states up to the energy $\eps$ in a box of side $L$, for $a/L\le\eps\le\eps_1$. Theorem~\ref{thm:model} applies this to the electron model of~\cite{Ozo27}. There it is expensive to add charge and cheap to move charge around inside.

\subsection*{Why ask}
A static response to transverse waves that stays above a positive constant as the wavelength grows distinguishes a superconductor from a metal and from an insulator~\cite{SWZ93}, \cite[Section~5]{Sca17}. One usually expects it together with pairs of electrons that can be added at a cost that vanishes in large samples. But the model of~\cite{Ozo27} has this response although every fixed change of its charge costs energy. One could then expect that everything about the charge becomes stiff. Theorem~\ref{thm:main} excludes this for forces of finite range. For superfluids with a sound mode such a connection has long been known.

\subsection*{What was known}
The general picture is old. In superfluids and superconductors with short-range forces the superfluid density, the sum rule for the first moment of the density and a sound mode belong together, and the fluctuations of the number of particles in a region grow like its surface times a logarithm. We derive lower bounds of this kind for local systems from the energy of static waves, without assuming a sound mode or an order parameter.

Hohenberg and Martin~\cite[Section~IV]{HM65} give the density response of a condensed Bose system in the hydrodynamic region, with its sound poles and sum rules. For lattice electrons, gauge invariance fixes the static longitudinal current response, and in the limit of long waves the static transverse response differs from it by the superfluid density~\cite{SWZ93,Sca17}. Without translation symmetry the sound mode need not carry the whole first moment. In the Heisenberg antiferromagnet, where spin plays the role of charge, Stringari~\cite[Section~2]{Str94} assigns to single magnons the contribution $\frac12\rho_sq^2$ with the spin stiffness $\rho_s$. Giorgini, Pitaevskii and Stringari~\cite[Eq.~(49)]{GPS94} compute for a dilute Bose gas in a weak random potential that phonons contribute $\frac12\rho_sq^2$ and the other excitations $\frac12\rho_nq^2$, where $\rho_s$ and $\rho_n$ are the superfluid and the normal density. Zhang et al.~\cite{ZYN16} do the same for a Bose gas with spin-orbit coupling. They observe that the contributions of the gapped branch to the longitudinal and to the transverse response agree as $q\to0$. This is close to the idea of our proof. Sum rules in the presence of a condensate are reviewed in~\cite{Str95}. These arguments start from hydrodynamics, from a known branch of excitations or from an order parameter. Delacr\'etaz, Hofman and Mathys~\cite{DHM20} replace the broken symmetry by an anomalous Ward identity in the hydrodynamic theory of a superfluid. Here the input is locality, gauge covariance, a unique ground state and the energy of static waves.

It is also known that the number of particles in a ball of radius $r$ in a three-dimensional superfluid has a variance of order $r^2\log r$, see Astrakharchik, Combescot and Pitaevskii~\cite{ACP07}. They derive it from a structure factor that is linear at small wave numbers. Our step from $S(p)\ge c|p|$ to the logarithm is of this standard kind.

Among rigorous relations between charge and low-energy states, Watanabe~\cite{Wat17} shows that the charge susceptibility vanishes if the excitations with unchanged charge have a gap. Tasaki and Watanabe~\cite{TW21} prove that off-diagonal long-range order forces the charge gap to vanish. Onishi and Fu~\cite{OF25} relate the coefficient of $|p|^2$ in the static structure factor to optical and geometric properties of the ground state.

Several recent preprints are close to our results. Misaki~\cite[Theorems~2.4--2.6]{Mis26a} studies the three-dimensional Bose--Hubbard model at weak coupling in finite boxes. At every nonzero wave vector more than $90\%$ of the inelastic part of the static density susceptibility lies below an energy of order $|p|$ for small $p$. This is the moment with weight $1/\omega$. It does not control the moment with weight $\omega$ that we need, and the proof uses condensation in one translation-invariant model. Theorem~1.3 of~\cite{Mis26b} concerns translation-invariant models in two dimensions. It assumes that states of definite charge and momentum, with spectral support within a vanishing distance of the lowest energy for their charge, converge locally to a translation-invariant state with a metallic optical response without Drude weight. Then for every fixed window of positive energies, measured from this lowest energy, the number of states with this charge in it exceeds every power of the volume once the volume is large. This is more than our count, but the window is fixed before the volume, and both translation symmetry and the optical assumption are used. Theorem~1.2 of~\cite{Mis26c} says that in a limit of growing square tori, under a similar optical assumption along one axis and without translation symmetry, $S(p)$ is at least of order $|p|^2\log(1/|p|)$ for small $p$ along this axis. By Theorem~1.4 of~\cite{Mis26d}, in two dimensions and under its hypotheses, the uniform optical response at a fixed imaginary frequency is the long-wave limit of the longitudinal response. We need such a comparison at energies that shrink in proportion to $|p|$ and in finite boxes. Lemma~3.5 of~\cite{Mis26c} gives one for shrinking energies, but in the limit of growing square tori and along one axis: if the longitudinal response at imaginary frequency $\nu$ is at most of order $\nu+p$ for all small $p$, it differs from the uniform one by at most a constant times $p^2/\nu$. The proof uses finite time windows and analyticity in $p$. Our Lemma~\ref{lem:step} is of this kind, for every fixed polarization in finite boxes and without a bound at $p=0$. Misaki~\cite{Mis26e} also proves condensation and a positive stiffness, bounded by the Drude weight, in the three-dimensional spin-$\frac12$ XY model, and D'Ambrosio~\cite{DAm26} proves that condensation implies a static transverse stiffness in the Bose--Hubbard model, for potentials along a lattice axis. These are results about stiffness and not about its consequences for the density. An upper bound of order $L\log L$ for the variance of the charge in an $L\times L$ square is stated by Bai~\cite{Bai26} for a class of two-dimensional ground states.

\subsection*{Idea of the proof}
Apply a weak static potential $f$. The second derivative of the ground energy in its strength is a local term minus a susceptibility. The susceptibility is twice the sum over excited states of the squared matrix elements of the current divided by the excitation energy. Four facts are combined.

\emph{Longitudinal waves cost nothing.} A potential that is a gradient can be removed by changing phases. So for a gradient the local term and the susceptibility cancel exactly. For a transverse wave of unit polarization they do not: by hypothesis at least $\kappa$ per site is left for its real and imaginary part together.

\emph{Fast motions do not see the difference.} The part of the susceptibility that comes from excitation energies well above $1/T$ can be computed by watching the system for a time $T$. In this time a local disturbance spreads over a distance of order $T$. Take a longitudinal wave, keep its polarization, and turn its wave vector $p$ by a right angle in the plane of two axes. Other coordinates of $p$ are dropped, so the new wave vector is not longer. For small $p$ the new wave is transverse up to a small part. If $T|p|$ is small, both waves look like the same constant field over this distance, and the system cannot tell them apart in the time $T$. So the local term minus the fast part of the susceptibility is almost the same for both.

\emph{Slow motions carry the difference.} For the new wave this quantity is at least $\kappa$ per site, up to a small error. For the longitudinal wave it is equal to the slow part of the susceptibility. So the slow part is at least $\kappa$ per site, up to a small error. The line between slow and fast is not sharp, but energies far above $1/T$ contribute only a small part of $\kappa$. The rest comes from energies at most of order $1/T$, that is, of order $|p|$.

\emph{Slow longitudinal current is moving charge.} Since charge is conserved, the matrix elements of the longitudinal current are $\omega$ times those of the density, up to a factor of order $1/|p|$ that depends only on $p$. So the low-energy part of the longitudinal susceptibility per site is the low-energy part of the first moment of the density times a factor close to $2/|p|^2$. This turns $\kappa$ into $(\kappa/2)|p|^2$.

The main point is to keep $T|p|$ at a fixed small value. The obvious bound for the dependence of the response on $p$ grows exponentially in $T$, and it would only allow $T|p|\to0$. But up to a small error the response is a trigonometric polynomial of degree of order $T$ in each coordinate of $p$, and it is bounded at all small $p\ne0$. Such polynomials change by at most a constant times $T|p|$ times their maximum. This must be done on the finite grid of allowed wave vectors, without assuming a bound at $p=0$, where the hypothesis says nothing (Lemma~\ref{lem:grid}).

For the number of states the difficulty is that, without translation symmetry, one excited state may contribute at many wave vectors. But the cancellation for gradients holds on the whole space of gradients, and this bounds the sum of all contributions of one state.

\section{The results}\label{sec:results}

\subsection*{Lattice, waves and systems}
Let $d\ge2$ and $L\ge1$ be integers, $\Lambda=(\Z/L\Z)^d$ and $V=L^d$, with unit steps $e_1,\dots,e_d$. Let $\dist(x,y)$ be the least integer $r\ge0$ such that $y-x$ is the class of a vector in $\{-r,\dots,r\}^d$. It satisfies the triangle inequality, and at most $(2r+1)^d$ sites have distance at most $r$ from a given site. A \emph{bond} is a pair $b=(x,j)$ with $x\in\Lambda$ and $1\le j\le d$. It leads from its origin $x(b)=x$ to $x+e_j$. A \emph{potential} is a real function $A$ on the bonds. The gradient of a function $\varphi$ on $\Lambda$ is $(\nabla\varphi)(x,j)=\varphi(x+e_j)-\varphi(x)$.

A vector $p\in\R^d$ is \emph{allowed} if $Lp_j\in2\pi\Z$ for all $j$. Then $\zeta_p(x)=e^{ip\cdot x}$ is well defined on $\Lambda$. For $z\in\C^d$ let
\[
w_{p,z}(x,j)=z_je^{ip\cdot x},\qquad Z_j(p)=e^{ip_j}-1,\qquad\text{so that }\nabla\zeta_p=w_{p,Z(p)} .
\]
We write $|\cdot|$ for Euclidean norms and $\ip{\cdot}{\cdot}$ for inner products, linear in the second argument. We call $z$ a \emph{transverse unit vector} for $p$ if $|z|=1$ and $\ip{Z(p)}z=\sum_j\overline{Z_j(p)}\,z_j=0$. This means that $w_{p,z}$ is orthogonal to the gradient of $\zeta_p$.

A \emph{system} on $\Lambda$ consists of a finite-dimensional Hilbert space, a Hermitian operator $H(A)$ for every potential $A$, and a Hermitian operator $N_x$ for every $x\in\Lambda$, the charge at $x$. Let
\[
Q=\sum_{x\in\Lambda}N_x,\qquad P_\varphi=\sum_{x\in\Lambda}\varphi(x)N_x,\qquad K=H(0),
\]
and let $E(A)$ be the lowest eigenvalue of $H(A)$. We use the following hypotheses with constants $R,n\in\{0,1,2,\dots\}$ and $B,\kappa,p_0>0$.
\begin{itemize}
\item[(S)] \emph{Short range.} The $N_x$ commute with each other and have norm at most $B$. There are Hermitian operators $h_{x,\sigma}(A)$, $1\le\sigma\le n$, that commute with $Q$, such that $H(A)=\sum_{x}\sum_{\sigma}h_{x,\sigma}(A)$ and
\begin{itemize}
\item[(S1)] $h_{x,\sigma}(A)$ depends only on the values of $A$ on bonds whose origin has distance at most $R$ from $x$;
\item[(S2)] if $\dist(x,y)>R$, then $h_{x,\sigma}(A)$ commutes with $N_y$ and with $h_{y,\sigma'}(A')$, for all $\sigma,\sigma'$ and all potentials $A,A'$;
\item[(S3)] for all $A$ in a neighborhood of $0$, $h_{x,\sigma}$ is twice continuously differentiable at $A$, and $h_{x,\sigma}(A)$ and the first and second derivatives of $s\mapsto h_{x,\sigma}(A+sf)$ at $s=0$ have norm at most $B$ for every potential $f$ with values in $[-1,1]$.
\end{itemize}
\item[(G)] \emph{Gauge covariance.} $H(A+\nabla\varphi)=e^{iP_\varphi}H(A)e^{-iP_\varphi}$ for all potentials $A$ and all $\varphi\colon\Lambda\to\R$.
\item[(U)] \emph{Unique ground state.} The eigenvalue $E(0)$ of $K$ is simple. We fix a unit eigenvector $\Omega$.
\item[(T)] \emph{Transverse stiffness.} For every allowed $p$ with $0<|p|\le p_0$, every transverse unit vector $z$ for $p$ and every $\kappa'<\kappa$ we have, for all real $s$ sufficiently close to $0$,
\[
\sum_{f}\bigl(E(sf)+E(-sf)-2E(0)\bigr)\ge\kappa'Vs^2,
\]
where the sum is over the two potentials $f=\re w_{p,z}$ and $f=\im w_{p,z}$.
\end{itemize}

In words: (S) says that the energy is a sum of $n$ bounded terms per site, some of which may be zero, each of which feels the potential and the other terms only near its site, and that the total charge is conserved. Locality is expressed only by commutation. So the terms may be even operators of fermions. Condition (G) says that the potential couples to the charge as a vector potential does. By (U) the functions $s\mapsto E(sf)$ are twice differentiable at $0$, and (T) says that the sum of the two second derivatives is at least $\kappa$ per site. Both parts of the wave together have $\sum_bf_b^2$ equal to $V$. If $2\pi/L>p_0$, there is no allowed $p$ as in (T), and then (T) is empty.

\subsection*{The general theorem}
Let $\psi_i$ be an orthonormal basis of eigenvectors of $K$, $K\psi_i=(E(0)+\omega_i)\psi_i$. For allowed $p$ let $\rho_p=\sum_xe^{ip\cdot x}N_x$ and
\[
\mu_i(p)=\frac1{2V}\Bigl(|\ip{\psi_i}{\rho_p\Omega}|^2+|\ip{\psi_i}{\rho_{-p}\Omega}|^2\Bigr).
\]
The first energy moment of the density response, its part at excitation energies in $(0,C|p|]$ for a number $C>0$, and the static structure factor are
\[
m_1(p)=\sum_{\omega_i>0}\omega_i\mu_i(p),\qquad m_1^\low(p,C)=\sum_{0<\omega_i\le C|p|}\omega_i\mu_i(p),\qquad S(p)=\sum_{\omega_i>0}\mu_i(p).
\]
The ground state is left out. For a Hermitian operator $X$ let $\Var_\Omega(X)=\ip\Omega{X^2\Omega}-\ip\Omega{X\Omega}^2$. Let $\Box_m=\{0,\dots,m-1\}^d$ and $N(t+\Box_m)=\sum_{y\in\Box_m}N_{t+y}$, the charge in the cube of side $m$ at $t\in\Lambda$.

\begin{theorem}\label{thm:main}
Let $d\ge2$, $R,n\in\{0,1,2,\dots\}$ and $B,\kappa,p_0>0$. There are positive constants $c,C,p_1,a,b,\eps_1$ and an integer $m_0\ge2$ with $C\ge1$ and $p_1\le\min(p_0,1)$, which depend only on $d,R,n,B,\kappa,p_0$, and for every $0<\delta<1$ there are constants $C_\delta\ge1$ and $0<p_\delta\le\min(p_0,1)$, which depend only on the same parameters and $\delta$, such that the following holds for every $L\ge1$ and every system on $(\Z/L\Z)^d$ with {\rm(S)}, {\rm(G)}, {\rm(U)} and {\rm(T)}.
\begin{enumerate}
\item[(i)] $Q\Omega=q_0\Omega$ with $q_0=\ip\Omega{Q\Omega}$, and $K$ and $Q$ have a joint orthonormal eigenbasis.
\item[(ii)] Take any orthonormal eigenbasis of $K$ and any allowed $p$. If $0<|p|\le p_1$, then
\[
c|p|^2\le m_1^\low(p,C)\le m_1(p)\le C|p|^2,\qquad S(p)\ge c|p| .
\]
If $0<\delta<1$ and $0<|p|\le p_\delta$, then
\[
m_1^\low(p,C_\delta)\ge(1-\delta)\,\frac\kappa2\,|p|^2 .
\]
\item[(iii)] If $a/L\le\eps\le\eps_1$, then the eigenvectors $\psi$ of $K$ with $Q\psi=q_0\psi$ and an excitation energy in $(0,\eps]$ span a space of dimension at least $b(L\eps)^d$.
\item[(iv)] For all integers $m\ge m_0$ with $2m\le L$,
\[
\frac1V\sum_{t\in\Lambda}\Var_\Omega\bigl(N(t+\Box_m)\bigr)\ge b\,m^{d-1}\log m .
\]
\end{enumerate}
\end{theorem}

We call the last bound in (ii) the \emph{stiffness bound}. Condition (T) bounds the sum of the curvatures for two real waves, and these two need not be equal. The factor $\frac12$ comes from the normalization of $m_1$: the second derivative of the energy contains twice a sum over excited states, and $m_1$ is such a sum without the $2$, see~\eqref{eq:norm}. A classical superflow energy $\frac12\rho_s\sum_bA_b^2$ for transverse potentials $A$ gives (T) with $\kappa=\rho_s$. Then $(\kappa/2)|p|^2$ is the contribution $\frac12\rho_s|p|^2$ of the gapless mode to the first moment that is known from~\cite{Str94,GPS94,ZYN16}. So this value, with $\kappa$ from static transverse waves in the place of $\rho_s$, is a lower bound for the part of $m_1(p)$ at energies of order $|p|$, up to a factor that is as close to $1$ as one likes if $C_\delta$ is large and $|p|$ is small.

In the harmonic model of sound the constant $\kappa/2$ cannot be raised. Its energy is $\frac g2\sum_xn_x^2+\frac\kappa2\sum_b\bigl((\nabla\theta)_b-A_b\bigr)^2$ with $g>0$, conjugate variables $n_x$ and $\theta_x$, and total charge zero. Here the left side in (T) is exactly $\kappa Vs^2$. The whole first moment is $(\kappa/2)|Z(p)|^2\le(\kappa/2)|p|^2$, and it lies at the single energy $(g\kappa)^{1/2}|Z(p)|$. But the terms of this model are unbounded, so it does not satisfy (S), and we do not claim that the constant is optimal under our hypotheses.

If the joint distribution of the charges $N_x$ in the state $\Omega$ is invariant under translations, then the variances in (iv) are all equal, and every single cube satisfies the bound. Since $|p|\ge2\pi/L$ for every allowed $p\ne0$, the bounds in (ii) hold down to the smallest wave vector of each large box. The upper bound for $m_1$ is the usual sum rule together with locality. It is part of the statement because it shows that $m_1^\low(p,C)$ is a fixed share of $m_1(p)$.

\subsection*{The electron model}
Let $d=3$ and $L\ge4$. We recall the model of~\cite[Section~2]{Ozo27} on the full periodic cube $\Lambda=(\Z/L\Z)^3$. For signed steps we write $A(x,e_i)=A(x,i)$ and $A(x,-e_i)=-A(x-e_i,i)$. A \emph{frame} is a triple $f=(f_1,f_2,f_3)$ of steps $f_i=\pm e_{\pi(i)}$ with a permutation $\pi$. There are $48$ frames. For every $x\in\Lambda$, every frame $f$ and $i\in\{1,2,3\}$ there is a \emph{register} $(x,f,i)$ of $2\cdot10^{17}$ orbitals with the numbers $0,\dots,2\cdot10^{17}-1$. Each orbital can hold an electron of either spin. The Hilbert space is the full Fock space. A register can store a \emph{label} $l\in I=\{-10^{17},\dots,10^{17}-1\}$. If $i\in\{1,2\}$, the label $l$ means that one pair of electrons is in the orbital $10^{17}+l$ and the other orbitals are empty. If $i=3$, it means that the orbitals $0,\dots,10^{17}+l-1$ hold a pair each and the others are empty. All other states of a register are invalid. Let $\varrho(l)=\frac12(1+\cos(10^{-17}\pi l))$. For a register $r$ and $s\in\Z$ let $Y_r^s$ be the operator that replaces the label $l$ of $r$ by $l+s$ with the factor $\varrho(l)\varrho(l+s)$ if $l+s\in I$, and that is zero on all other states of $r$. The Hamiltonian $H(A)$ is the sum of the following terms over all $x$, all frames $f$ and, in (H1) and (H4), all $i\in\{1,2,3\}$. The names are those of~\cite{Ozo27}. The terms (H2) there are absent on the full periodic cube.
\begin{itemize}
\item[(H1)] The projection to the states in which the register $(x,f,i)$ is invalid.
\item[(H3)] The projection to the states with $\sum_{i=1}^3\bigl(l(x,f,i)-l(x-f_i,f,i)\bigr)\ne0$, where $l(r)$ is the label of $r$, and $l(r)=0$ if $r$ is invalid.
\item[(H4)] With $j=i+1$ and $k=i+2$ modulo $3$, the term
\[
-\Bigl(\tfrac{51}{100}W^0+\tfrac{49}{200}\bigl(e^{i\alpha}W^1+e^{-i\alpha}W^{-1}\bigr)\Bigr),\quad
W^s=Y^s_{(x,f,j)}\,Y^s_{(x+f_j,f,k)}\,Y^{-s}_{(x+f_k,f,j)}\,Y^{-s}_{(x,f,k)},
\]
where $\alpha=2A(x,f_2)$ if $i=1$, $\alpha=-2A(x,f_1)$ if $i=2$, and $\alpha=0$ if $i=3$.
\end{itemize}
Let $N_x$ be the number of electrons at the site $x$. So $Q$ is the number of all electrons. Let $N_\Lambda=96(10^{17}+2)L^3$. This is the number of electrons if all registers are valid and all labels are zero.

\begin{theorem}\label{thm:model}
There are integers $R,n\ge0$ and $m_0\ge2$ and positive constants $B,\kappa,p_0$ and $c,C,p_1,a,b,\eps_1$ with $C\ge1$ and $p_1\le\min(p_0,1)$, and for every $0<\delta<1$ there are constants $C_\delta\ge1$ and $0<p_\delta\le\min(p_0,1)$, all independent of $L$, such that the following holds for the electron model and all $L\ge4$.
\begin{enumerate}
\item[(i)] The model satisfies {\rm(S)}, {\rm(G)} and {\rm(T)} with the constants $R,n,B,\kappa,p_0$. We have $E(A)\ge E(0)$ for every potential $A$. The ground state of $K$ is unique up to a factor and has exactly $N_\Lambda$ electrons.
\item[(ii)] The statements {\rm(i)--(iv)} of Theorem~\ref{thm:main} hold for the model with $d=3$, $q_0=N_\Lambda$ and the constants $c,C,p_1,a,b,\eps_1,m_0,C_\delta,p_\delta$. If the model satisfies {\rm(T)} for all $L\ge4$ with other constants $\tilde\kappa,\tilde p_0>0$ in place of $\kappa,p_0$, then the stiffness bound holds for all $L\ge4$ with $\tilde\kappa$ in place of $\kappa$ and with constants $C_\delta\ge1$ and $0<p_\delta\le\min(\tilde p_0,1)$ that depend only on $\tilde\kappa$, $\tilde p_0$ and $\delta$.
\item[(iii)] For every integer $q\ne0$ there is a number $L_q\ge4$ such that for all $L\ge L_q$ there are unit vectors with exactly $N_\Lambda+q$ electrons, and $\ip v{H(A)v}\ge E(A)+1$ for all these vectors $v$ and all potentials $A$.
\end{enumerate}
\end{theorem}

So for each fixed integer $q\ne0$ and all $L\ge L_q$ there are at least $b(L\eps)^3$ independent excited states with $N_\Lambda$ electrons and excitation energy at most $\eps$, for every $\eps\in[a/L,\eps_1]$, while every state with $N_\Lambda+q$ electrons has an energy of at least one unit above the ground energy. Part (iii) and the facts about the ground state in (i) are results of~\cite{Ozo27}.

\subsection*{Limits of the result}
The forces have finite range. Long-range electric repulsion between the charges is not covered, and it is known to change the low-energy motion of charge: in three-dimensional metals with this repulsion $S(p)$ is generally proportional to $|p|^2$ for small $p$~\cite[Section~II]{OF25}, which is less than the bound in Theorem~\ref{thm:main}(ii). Everything is at temperature zero, with a unique ground state in each finite periodic box and with a static classical potential. Apart from the sum rule, all bounds are lower bounds. They do not say that the weight at low energy belongs to one sharp mode with the dispersion of sound, and we do not claim that the number of states in Theorem~\ref{thm:main}(iii) is optimal. A share of the density response at low energy says nothing about electrical resistance. The hypothesis (T) is sufficient but not necessary: an ordinary metal also has charge motion at low energy, and its static transverse stiffness vanishes in the limit of long waves~\cite[Section~5]{Sca17}. The moments are averaged over $p$ and $-p$, and we do not prove the lower bounds for $m_1^\low$ for each sign separately. In $S(p)$ both signs contribute the same, since the $N_x$ commute. We give no numerical values of $C_\delta$ and $p_\delta$, and nothing for $\delta=0$: in our proof $C_\delta\to\infty$ and $p_\delta\to0$ as $\delta\to0$. The constants can be read off from the proof, but for the electron model, with its $2.88\cdot10^{19}$ orbitals per site, they are far from any practical size. In this model we do not say what a change of the charge by a multiple of $2L$ costs in a given box.

\section{The energy to second order}\label{sec:forms}

In Sections~\ref{sec:forms}--\ref{sec:proof} we fix a system with (S), (G), (U) and (T). A \emph{field} is a real function $f$ on the bonds, and $|f|^2=\sum_bf_b^2$. If $\mathcal Q$ is a quadratic form on fields and $w$ is a complex function on the bonds, we write
\[
\mathcal Q(w)=\mathcal Q(\re w)+\mathcal Q(\im w),\qquad |w|^2=\sum_b|w_b|^2 .
\]
So $|w_{p,z}|^2=V|z|^2$. By (S), $K$ and $Q$ commute. So $Q\Omega$ is an eigenvector of $K$ for the simple eigenvalue $E(0)$ or zero. This gives $Q\Omega=q_0\Omega$, and commuting Hermitian matrices have a joint orthonormal eigenbasis. This is Theorem~\ref{thm:main}(i). Let $\psi_i$ be any orthonormal eigenbasis of $K$ with excitation energies $\omega_i\ge0$. We call $i$ \emph{excited} if $\omega_i>0$. By (U) there is exactly one other index, and its $\psi_i$ is a multiple of $\Omega$.

For $|t|\le\pi$ we have $\frac2\pi|t|\le|e^{it}-1|\le|t|$. So
\begin{equation}\label{eq:Z}
\tfrac12|p|\le|Z(p)|\le|p|\qquad\text{if }|p|\le1 .
\end{equation}

\subsection*{Derivatives}
For a field $f$ let $J(f)$ and $H''(f)$ be the first and the second derivative of $s\mapsto H(sf)$ at $s=0$, and $\cD(f)=\ip\Omega{H''(f)\Omega}$. Let $1_b$ be the field that is $1$ on $b$ and $0$ on the other bonds, and $J_b=J(1_b)$. Since $H$ is twice continuously differentiable near $0$,
\begin{equation}\label{eq:quad}
J(f)=\sum_bf_bJ_b,\qquad \cD(f)=\sum_{b,c}f_b\cD_{bc}f_c,\qquad \cD_{bc}=\tfrac14\bigl(\cD(1_b+1_c)-\cD(1_b-1_c)\bigr).
\end{equation}
The $J_b$ are Hermitian, and $\cD_{bc}=\cD_{cb}$ is real. Let
\[
h_0=n(2R+1)^d,\qquad A_0=1+(h_0+1)B,\qquad M=1+h_0Bd(4R+1)^d .
\]

\begin{lemma}\label{lem:local}
{\rm(a)} $\|J_b\|\le A_0$ for all $b$. If $\dist(x(b),x(c))>2R$, then $\cD_{bc}=0$. Moreover $\sum_c|\cD_{bc}|\le M$ for all $b$, and $|\cD(f)|\le M|f|^2$ for all fields $f$.

{\rm(b)} We assign the origin $x$ to $h_{x,\sigma}(0)$ and the origin $x(b)$ to $J_b$. Any two of these operators commute if their origins have distance greater than $3R$.
\end{lemma}

\begin{proof}
(a) By (S1) the term $h_{x,\sigma}$ contributes to $J_b$ only if $\dist(x,x(b))\le R$. There are at most $h_0$ such terms, and each contributes at most $B$. If $\dist(x,x(c))>R$, then $h_{x,\sigma}$ has the same values on the lines in the directions $1_b+1_c$ and $1_b-1_c$. If $\dist(x,x(b))>R$, then its values on these two lines are exchanged by $s\mapsto-s$. In both cases its contribution to $\cD_{bc}$ is zero. So at most $h_0$ terms contribute to $\cD_{bc}$, and none if $\dist(x(b),x(c))>2R$. Each contributes at most $B$, because $1_b\pm1_c$ has values in $[-1,1]$ if $b\ne c$, and $\cD_{bb}=\cD(1_b)$. At most $d(4R+1)^d$ bonds $c$ have $\dist(x(b),x(c))\le2R$. This proves the bound for the row sums. The last bound follows from $2|f_bf_c|\le f_b^2+f_c^2$ and the symmetry of $\cD_{bc}$.

(b) In (S2) the potentials $A$ and $A'$ are independent. So we can differentiate in each of them, and derivatives of $h_{x,\sigma}$ at $0$ commute with $h_{y,\sigma'}(0)$ and with its derivatives if $\dist(x,y)>R$. The terms that contribute to $J_b$ have distance at most $R$ from $x(b)$.
\end{proof}

\subsection*{Gradients and transverse waves}
For a set $I$ of excited indices let
\[
\chi_I(f)=2\sum_{i\in I}\frac{|\ip{\psi_i}{J(f)\Omega}|^2}{\omega_i},\qquad \chi=\chi_I\text{ for the set of all excited indices},\qquad \cK=\cD-\chi .
\]
The form $\cK$ is the second derivative of the ground energy, that is, of $s\mapsto E(sf)$ at $s=0$. We only need that it is an upper bound for it.

\begin{lemma}\label{lem:gauge}
{\rm(a)} For all $\varphi\colon\Lambda\to\R$ and all sets $I$ of excited indices,
\[
\cK(\nabla\varphi)=0,\qquad \chi_I(\nabla\varphi)=2\sum_{i\in I}\omega_i|\ip{\psi_i}{P_\varphi\Omega}|^2\le M|\nabla\varphi|^2 .
\]

{\rm(b)} Let $p$ be allowed with $0<|p|\le\min(p_0,1)$, $u=Z(p)/|Z(p)|$, and $z\in\C^d$ with $|z|=1$. Then
\[
\cK(w_{p,z})\ge\kappa\bigl(1-|\ip uz|^2\bigr)V .
\]
\end{lemma}

\begin{proof}
(a) Write $P=P_\varphi$. By (G), $H(s\nabla\varphi)=e^{isP}Ke^{-isP}$. So $J(\nabla\varphi)=i(PK-KP)$ and $H''(\nabla\varphi)=2PKP-P^2K-KP^2$. The first formula gives $\ip{\psi_i}{J(\nabla\varphi)\Omega}=-i\omega_i\ip{\psi_i}{P\Omega}$ and the formula for $\chi_I$. The second one gives
\[
\cD(\nabla\varphi)=2\ip{P\Omega}{(K-E(0))P\Omega}=2\sum_i\omega_i|\ip{\psi_i}{P\Omega}|^2=\chi(\nabla\varphi).
\]
Now $\chi_I\le\chi=\cD$ on gradients, and Lemma~\ref{lem:local}(a) gives the bound.

(b) For a field $f$ let $a_i=\ip{\psi_i}{J(f)\Omega}$ and $\vartheta=-\sum_{\omega_i>0}(a_i/\omega_i)\psi_i$. This vector is orthogonal to $\Omega$. The quotient
\[
q_f(s)=\frac{\ip{\Omega+s\vartheta}{H(sf)(\Omega+s\vartheta)}}{1+s^2\|\vartheta\|^2}
\]
is at least $E(sf)$, is twice continuously differentiable near $0$, and $q_f(0)=E(0)$. Its second derivative at $0$ is
\[
\cD(f)+4\re\ip\vartheta{J(f)\Omega}+2\ip\vartheta{(K-E(0))\vartheta}=\cD(f)-4\sum_{\omega_i>0}\frac{|a_i|^2}{\omega_i}+2\sum_{\omega_i>0}\frac{|a_i|^2}{\omega_i}=\cK(f).
\]
Hence
\begin{equation}\label{eq:trial}
E(sf)+E(-sf)-2E(0)\le q_f(s)+q_f(-s)-2q_f(0)=\cK(f)s^2+o(s^2)\qquad(s\to0).
\end{equation}
Let $\alpha=\ip uz$ and $y=z-\alpha u$. Then $\ip{Z(p)}y=0$ and $|y|^2=1-|\alpha|^2$. The difference $w_{p,z}-w_{p,y}=\alpha w_{p,u}$ is the gradient of $\alpha\zeta_p/|Z(p)|$. So $\re w_{p,z}$ and $\re w_{p,y}$ differ by the gradient of a real function, and the same holds for the imaginary parts. By (G), $E(s\re w_{p,z})=E(s\re w_{p,y})$ for all $s$, and similarly for the imaginary parts. If $y\ne0$, we use (T) for the vector $y/|y|$ with $s|y|$ in place of $s$. For every $\kappa'<\kappa$ and small $s$ the sum of the left side of~\eqref{eq:trial} over $f=\re w_{p,z}$ and $f=\im w_{p,z}$ is at least $\kappa'V|y|^2s^2$. So $\cK(w_{p,z})\ge\kappa'V|y|^2$ for all $\kappa'<\kappa$. If $y=0$, the left sides are zero, and $\cK(w_{p,z})\ge0$.
\end{proof}

\subsection*{The time filter}
For $T>0$ and $\omega>0$ let $r_T(\omega)=2(1-\cos T\omega)/(T\omega)^2$. Then
\begin{equation}\label{eq:rT}
0\le r_T(\omega)\le\min\Bigl(1,\frac4{(T\omega)^2}\Bigr),\qquad \int_0^T\Bigl(1-\frac tT\Bigr)^2\sin(t\omega)\,dt=\frac{1-r_T(\omega)}\omega .
\end{equation}
The integral is computed by two integrations by parts. Let
\[
\chi^\slow_T(f)=2\sum_{\omega_i>0}r_T(\omega_i)\frac{|\ip{\psi_i}{J(f)\Omega}|^2}{\omega_i},\qquad F_T=\cK+\chi^\slow_T=\cD-(\chi-\chi^\slow_T).
\]
So $F_T$ is the local term minus the fast part of the susceptibility. Since $0\le\chi^\slow_T\le\chi$, Lemmas~\ref{lem:local} and~\ref{lem:gauge} give for allowed $p$ with $0<|p|\le\min(p_0,1)$, for $|z|=1$ and $u=Z(p)/|Z(p)|$,
\begin{equation}\label{eq:F}
\kappa\bigl(1-|\ip uz|^2\bigr)\le\tfrac1VF_T(w_{p,z})\le M,\qquad F_T(w_{p,u})=\chi^\slow_T(w_{p,u}).
\end{equation}
The equation holds because $w_{p,u}$ is a gradient. Let $\tau_t(X)=e^{itK}Xe^{-itK}$. For a field $f$ we insert the eigenbasis and get
\[
\im\ip\Omega{[\tau_t(J(f)),J(f)]\Omega}=\im\sum_i\bigl(e^{-it\omega_i}-e^{it\omega_i}\bigr)|\ip{\psi_i}{J(f)\Omega}|^2=-2\sum_i\sin(t\omega_i)|\ip{\psi_i}{J(f)\Omega}|^2 .
\]
With~\eqref{eq:quad} and~\eqref{eq:rT} it follows that
\begin{equation}\label{eq:Fbc}
F_T(f)=\sum_{b,c}f_bF_{bc}f_c,\qquad F_{bc}=\cD_{bc}+\int_0^T\Bigl(1-\frac tT\Bigr)^2\im\ip\Omega{[\tau_t(J_b),J_c]\Omega}\,dt ,
\end{equation}
and therefore, for every allowed $p$ including $p=0$ and every $z\in\C^d$,
\begin{equation}\label{eq:Fwave}
F_T(w_{p,z})=\sum_{b,c}F_{bc}\,\re\bigl(\overline{z_{j(b)}}\,z_{j(c)}\,e^{ip\cdot(x(c)-x(b))}\bigr),\qquad b=(x(b),j(b)).
\end{equation}

\section{Propagation}\label{sec:prop}

The following is a Lieb--Robinson bound~\cite{LR72}. The proof is the usual one, compare~\cite[Appendix~A]{HK06}. We include it because we need a weighted sum over all bonds, for operators whose locality is given only by commutation.

\begin{lemma}\label{lem:LR}
Let $s_0=(6R+1)^d$ and
\[
v=2A_0ns_0(1+e^{3R}),\qquad U_0=2A_0^2ds_0e^{3R},\qquad v_0=v+1,\qquad G_0=d(Me^{2R}+U_0).
\]
Then for all $T>0$
\[
\frac1V\sum_{b,c}e^{\dist(x(b),x(c))}|F_{bc}|\le G_0e^{v_0T} .
\]
\end{lemma}

\begin{proof}
Let $X_l$ be the finite list of all operators $J_b$ and $h_{x,\sigma}(0)$, and $x_l$ their origins. Their norms are at most $A_0$. For $t\ge0$ let
\[
W_l(t)=\sum_ce^{\dist(x_l,x(c))}\bigl\|[\tau_t(X_l),J_c]\bigr\| .
\]
By Lemma~\ref{lem:local}(b) at most $ds_0$ bonds contribute to $W_l(0)$, so $W_l(0)\le U_0$. Let $\mathcal N_l$ be the set of those indices $g$ for which $X_g$ is a term of $K$ and $\dist(x_g,x_l)\le3R$. It has at most $ns_0$ elements. The other terms of $K$ commute with $X_l$, so
\[
\frac d{dt}\tau_t(X_l)=i\sum_{g\in\mathcal N_l}[\tau_t(X_g),\tau_t(X_l)] .
\]
We take the commutator with $J_c$ and use $[[X,X'],J]=[X,[X',J]]-[X',[X,J]]$. This gives
\[
\bigl\|[\tau_t(X_l),J_c]\bigr\|\le\bigl\|[X_l,J_c]\bigr\|+2A_0\sum_{g\in\mathcal N_l}\int_0^t\Bigl(\bigl\|[\tau_{t'}(X_l),J_c]\bigr\|+\bigl\|[\tau_{t'}(X_g),J_c]\bigr\|\Bigr)dt' .
\]
For $g\in\mathcal N_l$ we have $e^{\dist(x_l,x(c))}\le e^{3R}e^{\dist(x_g,x(c))}$. So the sum over $c$ with weights gives, for $W(t)=\max_lW_l(t)$,
\[
W(t)\le U_0+2A_0ns_0(1+e^{3R})\int_0^tW(t')\,dt',
\]
and $W(t)\le U_0e^{vt}$ by Gr\"onwall's inequality. By~\eqref{eq:Fbc} and Lemma~\ref{lem:local}(a),
\[
\sum_ce^{\dist(x(b),x(c))}|F_{bc}|\le Me^{2R}+\int_0^TU_0e^{vt}\,dt\le Me^{2R}+U_0Te^{vT}\le(Me^{2R}+U_0)e^{v_0T} .
\]
The sum over the $dV$ bonds $b$ gives the claim.
\end{proof}

\section{Interpolation on a finite grid}\label{sec:grid}

Let $\Theta_L=\frac{2\pi}L\Z/2\pi\Z$, a grid of $L$ points on the circle, and $\av g=\frac1L\sum_{t\in\Theta_L}g(t)$. For integers $l$ the average $\av{e^{ilt}}$ is $1$ if $L$ divides $l$, and $0$ otherwise. The following lemma is a version of Bernstein's inequality on the grid.

\begin{lemma}\label{lem:grid}
Let $k,L\ge1$ be integers with $4k\le L$. Let $U\colon\Theta_L\to\C$ be a linear combination of the functions $e^{ilt}$ with integers $-k\le l\le2k$, and $\|U\|=\max_{\Theta_L}|U|$.
\begin{enumerate}
\item[(a)] $|U(t+h)-U(t)|\le8k|h|\,\|U\|$ for all $t\in\Theta_L$ and all $h\in\frac{2\pi}L\Z$.
\item[(b)] If $|U(t)|\le y$ for all $t\ne0$ in $\Theta_L$, and $32\pi k\le L$, then $\|U\|\le2y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let
\[
\mathcal A(t)=\sum_{a=0}^{k-1}e^{-iat},\qquad \mathcal B(t)=\sum_{a'=-k}^{3k-1}e^{ia't},\qquad \mathcal R=\tfrac1k\mathcal A\mathcal B .
\]
Let $-k\le l\le2k$. Then $\av{\mathcal R(t)e^{-ilt}}$ is $\frac1k$ times the number of pairs $(a,a')$ for which $L$ divides $a'-a-l$. For each $a$ the number $a+l$ is in $[-k,3k-1]$. This interval contains $4k\le L$ integers, so there is exactly one $a'$, and the average is $1$. Hence $U(t)=\frac1L\sum_{t'\in\Theta_L}\mathcal R(t-t')U(t')$, first for $U=e^{ilt}$ and then for all $U$ as in the lemma.

The exponents in $\mathcal A$ are different modulo $L$, and so are those in $\mathcal B$. So $\av{|\mathcal A|^2}=k$ and $\av{|\mathcal B|^2}=4k$. Since $|e^{iah}-1|\le|a||h|$,
\[
\av{|\mathcal A(\cdot+h)-\mathcal A|^2}\le k(k|h|)^2,\qquad \av{|\mathcal B(\cdot+h)-\mathcal B|^2}\le4k(3k|h|)^2 .
\]
By the Cauchy--Schwarz inequality,
\[
\av{|\mathcal R(\cdot+h)-\mathcal R|}\le\tfrac1k\bigl(k^{1/2}\,k|h|\,(4k)^{1/2}+k^{1/2}\,(4k)^{1/2}\,3k|h|\bigr)=8k|h| ,
\]
and (a) follows.

(b) If $\|U\|$ is attained at some $t\ne0$, then $\|U\|\le y$. Otherwise $\|U\|=|U(0)|$. Since $L>1$, the point $2\pi/L$ is not $0$ in $\Theta_L$, and (a) gives $\|U\|\le y+8k\frac{2\pi}L\|U\|\le y+\frac12\|U\|$.
\end{proof}

\section{Comparison of longitudinal and transverse waves}\label{sec:compare}

Let
\[
p_*=\tfrac12\min(p_0,1),\qquad \eta=\tfrac1{32}p_*^2,\qquad \lambda=\max\Bigl(1,\frac{2v_0}\eta\Bigr),\qquad \theta_k=G_0e^{-k/2}\quad(k\ge1).
\]
We fix a number $0<\delta<1$ and choose an integer $k_0\ge1$, which depends on $\delta$, such that for all $k\ge k_0$
\begin{equation}\label{eq:k0}
G_0e^{-\eta k/2}\le1,\qquad \theta_k\le\min\Bigl(1,\frac{\delta\kappa}{16(d+2)}\Bigr).
\end{equation}

\begin{lemma}\label{lem:step}
Let $k\ge k_0$, $32\pi k\le L$, $T=k/\lambda$, $z\in\C^d$ with $|z|=1$, and $\Phi(p)=\frac1VF_T(w_{p,z})$. Let $p$ be allowed, and let $p^\circ$ be the vector $p$ with its $j$-th coordinate replaced by $0$. If $|p^\circ|\le p_*$ and $|p_j|\le p_*$, then
\[
|\Phi(p)-\Phi(p^\circ)|\le2\theta_k+17(M+1)k|p_j| .
\]
\end{lemma}

\begin{proof}
For $t\in\Theta_L$ let $S(t)$ be the value of $\Phi$ at $p^\circ+te_j$. By~\eqref{eq:Fwave} it is well defined. Let $S_k(t)$ be the part of the sum~\eqref{eq:Fwave} over pairs with $\dist(x(b),x(c))\le k$, divided by $V$. By the choice of $\lambda$ we have $v_0T\le\frac12\eta k\le\frac12k$. All $|z_j|$ are at most $1$. So Lemma~\ref{lem:LR} gives for all $t$
\begin{equation}\label{eq:trunc}
|S(t)-S_k(t)|\le G_0e^{v_0T-k}\le\theta_k,\qquad |S(t)|\le G_0e^{v_0T}\le G_0e^{\eta k/2} .
\end{equation}
If $\dist(x(b),x(c))\le k$, then the $j$-th coordinate of $x(c)-x(b)$ is the class of an integer $l$ with $|l|\le k$. So $S_k$ is a linear combination of $e^{ilt}$ with $|l|\le k$.

Let $\cW(t)=\bigl(\frac12(1+e^{it})\bigr)^k$ and $U=\cW S_k$. Then $U$ is a linear combination of $e^{ilt}$ with $-k\le l\le2k$. We have $|\cW|\le1$, $\cW(0)=1$ and
\[
|1-\cW(t)|\le k\,\bigl|1-\tfrac12(1+e^{it})\bigr|\le\tfrac12k|t| .
\]
If $p_*\le|t|\le\pi$, then $|e^{it}-1|\ge\frac12p_*$, and so $|\frac12(1+e^{it})|^2=1-\frac14|e^{it}-1|^2\le1-\frac1{16}p_*^2\le e^{-2\eta}$ and $|\cW(t)|\le e^{-\eta k}$.

We bound $U$ at the points $t\ne0$ of $\Theta_L$, represented by $0<|t|\le\pi$. If $|t|\le p_*$, then $p^\circ+te_j$ is allowed, not zero, and has length at most $2p_*=\min(p_0,1)$. So $0\le S(t)\le M$ by~\eqref{eq:F}, and $|U(t)|\le|S_k(t)|\le M+\theta_k\le M+1$. If $|t|\ge p_*$, then by~\eqref{eq:trunc} and~\eqref{eq:k0}
\[
|U(t)|\le|\cW(t)S(t)|+\theta_k\le G_0e^{-\eta k/2}+1\le2\le M+1 .
\]
By Lemma~\ref{lem:grid}(b), $\|U\|\le2(M+1)$. Now let $t=p_j$. We may assume $t\ne0$. Since $U(0)=S_k(0)$,
\[
S(t)-S(0)=\bigl(S(t)-S_k(t)\bigr)+\bigl(1-\cW(t)\bigr)S_k(t)+\bigl(U(t)-U(0)\bigr)+\bigl(S_k(0)-S(0)\bigr).
\]
The absolute values of the four parts are at most $\theta_k$, $\frac12k|t|(M+1)$, $16(M+1)k|t|$ and $\theta_k$.
\end{proof}

Let
\[
\theta_*=\min\Bigl(\frac1{16},\frac{\delta\kappa}{136(d+2)(M+1)}\Bigr),\qquad p_\delta=\min\Bigl(p_*,\frac{\sqrt\delta}8,\frac{\theta_*}{k_0+1}\Bigr).
\]

\begin{lemma}\label{lem:slow}
Let $p$ be allowed with $0<|p|\le p_\delta$, $u=Z(p)/|Z(p)|$, $k=\lfloor\theta_*/|p|\rfloor$ and $T=k/\lambda$. Then $k\ge\theta_*/(2|p|)$ and
\[
\tfrac1V\chi^\slow_T(w_{p,u})\ge\bigl(1-\tfrac12\delta\bigr)\kappa .
\]
\end{lemma}

\begin{proof}
Since $\theta_*/|p|\ge k_0+1\ge2$, we have $k\ge k_0$ and $k\ge\theta_*/(2|p|)$. An allowed $p\ne0$ has $|p|\ge2\pi/L$. So $2\pi k/L\le k|p|\le\theta_*\le\frac1{16}$, which gives $32\pi k\le L$. We apply Lemma~\ref{lem:step} with $z=u$.

Since $d\ge2$, there are axes $j\ne l$ with $p_j\ne0$. We turn $p$ by a right angle in the plane of these axes: let $p'_j=-p_l$ and $p'_l=p_j$, and let all other coordinates of $p'$ be $0$. This vector is allowed, and $0<|p'|\le|p|$. It is orthogonal to $p$, and $Z(p')$ is almost orthogonal to $Z(p)$:
\[
\ip{Z(p')}{Z(p)}=(e^{ip_l}-1)(e^{ip_j}-1)+(e^{-ip_j}-1)(e^{ip_l}-1)=-(e^{ip_l}-1)\,|e^{ip_j}-1|^2 .
\]
The absolute value is at most $|p_l|p_j^2\le|p'||p|^2$, and $|Z(p')||Z(p)|\ge\frac14|p'||p|$ by~\eqref{eq:Z}. So the unit vector $u'=Z(p')/|Z(p')|$ satisfies $|\ip{u'}u|\le4|p|$. Since $|p|^2\le\frac1{64}\delta$, \eqref{eq:F} for $p'$ and $z=u$ gives $\Phi(p')\ge\kappa(1-16|p|^2)\ge(1-\frac14\delta)\kappa$.

We set the coordinates of $p$ to zero one after the other, in $d$ steps, and the coordinates $p'_j$ and $p'_l$ in two more steps. In each step the assumptions of Lemma~\ref{lem:step} hold, since $|p|,|p'|\le p_*$. All changed coordinates are at most $|p|$ in absolute value, and $k|p|\le\theta_*$. So
\[
|\Phi(p)-\Phi(p')|\le|\Phi(p)-\Phi(0)|+|\Phi(0)-\Phi(p')|\le(d+2)\bigl(2\theta_k+17(M+1)\theta_*\bigr)\le\tfrac18\delta\kappa+\tfrac18\delta\kappa=\tfrac14\delta\kappa .
\]
Hence $\Phi(p)\ge(1-\frac12\delta)\kappa$, and $\Phi(p)=\frac1V\chi^\slow_T(w_{p,u})$ by~\eqref{eq:F}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Part (i) was proved in Section~\ref{sec:forms}. For $0<\delta<1$ let $\theta_*$ and $p_\delta$ be as in Section~\ref{sec:compare}, and let
\[
\beta_\delta=\Bigl(\frac{16M}{\delta\kappa}\Bigr)^{1/2},\qquad C_\delta=\max\Bigl(1,\frac{2\lambda\beta_\delta}{\theta_*}\Bigr).
\]
The constants without $\delta$ come from the case $\delta=\frac12$: let $p_1=p_{1/2}$, $C=\max(M,C_{1/2})$ and $c=\kappa/(4C)$.

\subsection*{The moments}
Let $p$ be allowed with $0<|p|\le1$, and $u=Z(p)/|Z(p)|$. Then $w_{p,u}$ is the gradient of $\zeta_p/|Z(p)|$. We apply Lemma~\ref{lem:gauge}(a) to the real and the imaginary part of this function. With $\alpha_i=\ip{\psi_i}{\rho_p\Omega}$ and $\alpha_i'=\ip{\psi_i}{\rho_{-p}\Omega}$ the matrix elements of $P_\varphi$ are $(\alpha_i+\alpha_i')/2$ for $\varphi=\re\zeta_p$ and $(\alpha_i-\alpha_i')/(2i)$ for $\varphi=\im\zeta_p$, and the sum of their squared absolute values is $(|\alpha_i|^2+|\alpha_i'|^2)/2$. So for every set $I$ of excited indices
\begin{equation}\label{eq:norm}
\frac1V\chi_I(w_{p,u})=\frac2{|Z(p)|^2}\sum_{i\in I}\omega_i\mu_i(p).
\end{equation}
For the set of all excited indices the left side is at most $M$, and $|Z(p)|\le|p|$. So $m_1(p)\le\frac12M|p|^2\le C|p|^2$.

Now let $0<\delta<1$ and $|p|\le p_\delta$, and let $k$ and $T$ be as in Lemma~\ref{lem:slow}. If $\omega_i>\beta_\delta/T$, then $r_T(\omega_i)\le4/\beta_\delta^2=\delta\kappa/(4M)$. So these $i$ contribute at most $\frac{\delta\kappa}{4M}\cdot\frac1V\chi(w_{p,u})\le\frac14\delta\kappa$ to $\frac1V\chi^\slow_T(w_{p,u})$. Since $r_T\le1$, the set $I$ of the excited indices with $\omega_i\le\beta_\delta/T$ has $\frac1V\chi_I(w_{p,u})\ge(1-\frac12\delta)\kappa-\frac14\delta\kappa=(1-\frac34\delta)\kappa$. Moreover $\beta_\delta/T=\lambda\beta_\delta/k\le2\lambda\beta_\delta|p|/\theta_*\le C_\delta|p|$. Since $2(1-\cos t)\ge t^2-\frac1{12}t^4$ and $|p|^2\le\frac1{64}\delta$, we have $|Z(p)|^2=\sum_j2(1-\cos p_j)\ge(1-\frac1{12}|p|^2)|p|^2\ge(1-\frac14\delta)|p|^2$. So~\eqref{eq:norm} gives
\[
m_1^\low(p,C_\delta)\ge\tfrac12|Z(p)|^2\bigl(1-\tfrac34\delta\bigr)\kappa\ge\bigl(1-\tfrac14\delta\bigr)\bigl(1-\tfrac34\delta\bigr)\frac\kappa2|p|^2\ge(1-\delta)\frac\kappa2|p|^2 .
\]
This is the stiffness bound. For $\delta=\frac12$ we get, since $C\ge C_{1/2}$,
\begin{equation}\label{eq:low}
m_1^\low(p,C)\ge\tfrac14\kappa|p|^2\qquad(p\text{ allowed, }0<|p|\le p_1).
\end{equation}
The right side is at least $c|p|^2$. All $\omega_i$ in this sum are at most $C|p|$, so $S(p)\ge m_1^\low(p,C)/(C|p|)\ge c|p|$. This proves (ii). The basis $\psi_i$ was arbitrary.

\subsection*{The number of states}
Now let $\psi_i$ be a joint eigenbasis of $K$ and $Q$. Since all $N_x$ commute with $Q$, the vectors $N_x\Omega$ are eigenvectors of $Q$ for $q_0$ or zero. So $\ip{\psi_i}{N_x\Omega}=0$ for all $x$ unless $Q\psi_i=q_0\psi_i$. Let $\varphi=\varphi_1+i\varphi_2$ be a complex function on $\Lambda$ and $P_\varphi=P_{\varphi_1}+iP_{\varphi_2}$. By Lemma~\ref{lem:gauge}(a) and $|\alpha+i\alpha'|^2\le2|\alpha|^2+2|\alpha'|^2$,
\begin{equation}\label{eq:allgrad}
\sum_i\omega_i|\ip{\psi_i}{P_\varphi\Omega}|^2\le\chi(\nabla\varphi_1)+\chi(\nabla\varphi_2)\le M|\nabla\varphi|^2 .
\end{equation}

Let $a=4\pi Cd$, $\eps_1=Cp_1$ and $a/L\le\eps\le\eps_1$. Let $J=\lfloor L\eps/(2\pi Cd)\rfloor$. The number in the brackets is at least $2$, so $J\ge L\eps/(4\pi Cd)$. Let $\cP$ be the set of all $p=\frac{2\pi}L\nu$ with $\nu\in\{1,\dots,J\}^d$. For $p\in\cP$ we have $0<|p|\le2\pi dJ/L\le\eps/C\le p_1\le1$. So different elements of $\cP$ are different modulo $2\pi$. For $p\in\cP$ let $\varphi_p=\zeta_p/(V^{1/2}|Z(p)|)$. The functions $\nabla\varphi_p=V^{-1/2}w_{p,Z(p)/|Z(p)|}$, $p\in\cP$, are orthonormal, and so are the complex conjugates $\nabla\overline{\varphi_p}$.

Fix an excited index $i$ and let $\alpha_p=\omega_i^{1/2}\ip{\psi_i}{P_{\varphi_p}\Omega}$. We use~\eqref{eq:allgrad} for $\varphi=\sum_{p\in\cP}\overline{\alpha_p}\varphi_p$ and keep only the index $i$ on the left. This gives
\[
\Bigl(\sum_{p\in\cP}|\alpha_p|^2\Bigr)^2\le M\sum_{p\in\cP}|\alpha_p|^2 ,\qquad\text{so}\qquad \sum_{p\in\cP}\omega_i|\ip{\psi_i}{P_{\varphi_p}\Omega}|^2\le M .
\]
In the same way $\sum_{p\in\cP}\omega_i|\ip{\psi_i}{P_{\overline{\varphi_p}}\Omega}|^2\le M$. On the other hand, by~\eqref{eq:low} and $|Z(p)|\le|p|$,
\[
\sum_{0<\omega_i\le C|p|}\omega_i\Bigl(|\ip{\psi_i}{P_{\varphi_p}\Omega}|^2+|\ip{\psi_i}{P_{\overline{\varphi_p}}\Omega}|^2\Bigr)=\frac2{|Z(p)|^2}\,m_1^\low(p,C)\ge\frac\kappa2\qquad(p\in\cP).
\]
Only indices with $Q\psi_i=q_0\psi_i$ contribute, and $C|p|\le\eps$. We sum over $p\in\cP$ and exchange the sums:
\[
\tfrac12\kappa J^d\le2M\cdot\#\{i:0<\omega_i\le\eps,\ Q\psi_i=q_0\psi_i\} .
\]
The $\psi_i$ that are counted here are orthonormal and belong to the space in (iii). So (iii) holds with $b_1=\kappa/(4M(4\pi Cd)^d)$ in place of $b$.

\subsection*{The variance}
Let $m\ge1$. For an excited index $i$ let $\Gamma_i(t)=\ip{\psi_i}{N(t+\Box_m)\Omega}$. Then $\Var_\Omega(N(t+\Box_m))=\sum_{\omega_i>0}|\Gamma_i(t)|^2$, because the component along $\Omega$ gives the square of the mean. Let $g_m(s)=\sum_{l=0}^{m-1}e^{ils}$. For allowed $p$ the substitution $x=t+y$ gives
\[
\sum_{t\in\Lambda}\zeta_p(t)\Gamma_i(t)=\sum_{y\in\Box_m}\overline{\zeta_p(y)}\,\sum_{x\in\Lambda}\zeta_p(x)\ip{\psi_i}{N_x\Omega}=\prod_{j=1}^d\overline{g_m(p_j)}\cdot\ip{\psi_i}{\rho_p\Omega} .
\]
Let $\cP$ be a set of allowed vectors that are different modulo $2\pi$. The functions $V^{-1/2}\zeta_p$, $p\in\cP$, are orthonormal, and so are their conjugates. By Bessel's inequality $\sum_t|\Gamma_i(t)|^2$ is at least $\frac1V\sum_{p\in\cP}|\sum_t\zeta_p(t)\Gamma_i(t)|^2$, and the same is true with $\overline{\zeta_p}=\zeta_{-p}$ in place of $\zeta_p$. We take the mean of the two bounds and sum over $i$:
\begin{equation}\label{eq:bessel}
\frac1V\sum_{t\in\Lambda}\Var_\Omega\bigl(N(t+\Box_m)\bigr)\ge\frac1V\sum_{p\in\cP}S(p)\prod_{j=1}^d|g_m(p_j)|^2 .
\end{equation}

Let $\gamma=p_1/(4\pi d)$, and let $m_0$ be an integer with $m_0\ge\max(4,2d/p_1,4/\gamma^2)$. Let $m\ge m_0$ and $2m\le L$. Let $\cP$ be the set of all $p=\frac{2\pi}L(l_1,\dots,l_d)$ with integers
\[
1\le l_1\le\gamma L,\qquad 0\le l_j\le\frac L{2\pi m}\quad(j\ge2).
\]
Then $0<|p|\le2\pi\gamma+(d-1)/m\le p_1/(2d)+(d-1)p_1/(2d)\le p_1$. So $S(p)\ge c|p|\ge c\cdot2\pi l_1/L$.

For $0\le s\le1/m$ we have $|g_m(s)-m|\le\sum_{l<m}ls\le\frac12m$, so $|g_m(s)|\ge\frac12m$. For each $j\ge2$ there are at least $L/(2\pi m)$ values of $l_j$. So the sum of $|g_m(2\pi l_j/L)|^2$ over $l_j$ is at least $\frac{L}{2\pi m}\cdot\frac{m^2}4=\frac{Lm}{8\pi}$.

For $s=2\pi l/L$ with $1\le l\le\gamma L$,
\[
s|g_m(s)|^2=s\,\frac{|e^{ims}-1|^2}{|e^{is}-1|^2}\ge\frac{2(1-\cos ms)}s=\frac L{\pi l}\Bigl(1-\cos\frac{2\pi ml}L\Bigr).
\]
Let $l_*=\lceil L/m\rceil$ and $h=\lfloor\log m/(2\log2)\rfloor$. Since $L/m\ge2$ and $m\ge4$, we have $l_*\le2L/m$, $h\ge\log m/(4\log2)$ and $2^h\le m^{1/2}$. So $2^hl_*\le2L/m^{1/2}\le\gamma L$. For $r=0,\dots,h-1$ consider the block $G\le l<2G$ with $G=2^rl_*$. These blocks are disjoint and contained in $[1,\gamma L]$. By the formula for a geometric sum and $0<2\pi m/L\le\pi$,
\[
\Bigl|\sum_{G\le l<2G}e^{2\pi iml/L}\Bigr|\le\frac2{|e^{2\pi im/L}-1|}\le\frac L{2m}\le\frac G2 .
\]
So the sum of $1-\cos(2\pi ml/L)$ over the block is at least $\frac12G$, and with the weights $1/l\ge1/(2G)$ it is at least $\frac14$. Hence
\[
\sum_{1\le l\le\gamma L}\frac{2\pi l}L\Bigl|g_m\Bigl(\frac{2\pi l}L\Bigr)\Bigr|^2\ge\frac L\pi\cdot\frac h4\ge\frac{L\log m}{16\pi\log2} .
\]
The right side of~\eqref{eq:bessel} is therefore at least
\[
\frac cV\cdot\frac{L\log m}{16\pi\log2}\cdot\Bigl(\frac{Lm}{8\pi}\Bigr)^{d-1}=b_2\,m^{d-1}\log m,\qquad b_2=\frac c{16\pi\log2\,(8\pi)^{d-1}} .
\]
So (iii) and (iv) hold with $b=\min(b_1,b_2)$. All constants depend only on $d,R,n,B,\kappa,p_0$, and $C_\delta$ and $p_\delta$ also on $\delta$. This completes the proof of Theorem~\ref{thm:main}.\qed

\section{Proof of Theorem~\ref{thm:model}}\label{sec:model}

\subsection*{What we use}
From~\cite{Ozo27} we use the following facts about the model on $\Lambda=(\Z/L\Z)^3$ with $L\ge4$, and nothing else. We do not prove them again.
\begin{itemize}
\item[(O1)] \cite[Proposition~1(a)]{Ozo27}: Every term of $H(A)$ is self-adjoint, has norm at most $1$ and commutes with the number of electrons.
\item[(O2)] \cite[Theorem~2(i)]{Ozo27}: $E(A)\ge E(0)$ for every potential $A$. The ground state of $H(A)$ is unique up to a factor and has exactly $N_\Lambda$ electrons. If $q\in\Z$ is not a multiple of $2L$, then $\ip v{H(A)v}\ge E(A)+1$ for every unit vector $v$ with exactly $N_\Lambda+q$ electrons.
\item[(O3)] \cite[Theorem~5]{Ozo27}: There are $c_0>0$ and $0<\ell_0<1$, independent of $L$, such that for every allowed $p$ with $0<|Z(p)|\le\ell_0$ and every transverse unit vector $z$ for $p$ the function $s\mapsto E(s\re w_{p,z})$ is twice continuously differentiable near $0$, and its second derivative at $0$ is at least $c_0L^3$.
\item[(O4)] \cite[Corollary~6(a) and its proof]{Ozo27}: If $q\in\Z$ and $L\ge4+|q|$, there are unit vectors with exactly $N_\Lambda+q$ electrons.
\end{itemize}

\subsection*{Short range}
We show (S) with $R=2$, $n=336$ and $B=6\cdot10^{19}$. We assign each term to the site $x$ in its definition. There are $48\cdot3$ terms (H1), $48$ terms (H3) and $48\cdot3$ terms (H4) at each site, so $336$ in total. The $N_x$ are commuting functions of the occupation numbers. Each site has $48\cdot3\cdot2\cdot10^{17}$ orbitals with two spin states, so $0\le N_x\le5.76\cdot10^{19}$. By (O1) the terms are self-adjoint, commute with $Q$ and have norm at most $1$.

A term at $x$ acts only on registers at sites of distance at most $1$ from $x$: the sites $x$ and $x-f_i$ for (H3), and $x$, $x+f_j$ and $x+f_k$ for (H4). All terms are even in the electron operators. If $\dist(x,y)>2$, then terms at $x$ and at $y$ act on different registers, so they commute, for any two potentials. If $\dist(x,y)>1$, a term at $x$ commutes with $N_y$. This is (S2).

Only the terms (H4) depend on the potential. Their phase $\alpha$ is $0$ or $\pm2$ times the value of $A$ on a single bond, and its origin has distance at most $1$ from $x$. This is (S1). The terms are smooth in $A$. Since $\|W^{\pm1}\|\le1$, along $s\mapsto A+sf$ with $f$ as in (S3) the first derivative has norm at most $2\cdot\frac{49}{200}\cdot2$ and the second one at most $2\cdot\frac{49}{200}\cdot4$. Both are less than $2$. This is (S3).

\subsection*{Gauge covariance}
The states of the occupation basis are eigenvectors of all $N_x$. Let $\varphi\colon\Lambda\to\R$. Conjugation with $e^{iP_\varphi}$ multiplies the matrix element between basis states $\xi$ and $\xi'$ by $e^{i(P(\xi)-P(\xi'))}$, where $P(\xi)$ is the eigenvalue of $P_\varphi$ at $\xi$. The terms (H1), (H3) and the operators $W^0$ are diagonal, so they do not change, and they do not depend on $A$. In (H4) with $i=3$ the operators $W^{\pm1}$ do not change the number of electrons at any site, and $\alpha=0$. For $i=1$, $W^1$ raises the label of $(x+f_2,f,3)$ and lowers the label of $(x,f,3)$ by one, and its other two registers keep their number of electrons. So $W^1$ moves one pair from $x$ to $x+f_2$. Conjugation multiplies it by $e^{2i(\varphi(x+f_2)-\varphi(x))}$, and this is the factor by which $e^{i\alpha}=e^{2iA(x,f_2)}$ changes if $\nabla\varphi$ is added to $A$. For $i=2$, $W^1$ raises the label of $(x,f,3)$ and lowers the label of $(x+f_1,f,3)$. It moves one pair from $x+f_1$ to $x$, and conjugation multiplies it by $e^{2i(\varphi(x)-\varphi(x+f_1))}$. This is the change of $e^{i\alpha}=e^{-2iA(x,f_1)}$. Here we used that $(\nabla\varphi)(x,f_i)=\varphi(x+f_i)-\varphi(x)$ also for negative steps $f_i$, by the sign convention for $A(x,-e_i)$. The operators $W^{-1}=(W^1)^*$ get the inverse factors. This proves (G).

\subsection*{Transverse stiffness}
We show (T) with $\kappa=2c_0$ and $p_0=\ell_0$. Let $p$ be allowed with $0<|p|\le\ell_0$, and let $z$ be a transverse unit vector for $p$. Then $0<|Z(p)|\le|p|\le\ell_0$ by~\eqref{eq:Z}. The vector $-iz$ is also a transverse unit vector, and $\im w_{p,z}=\re w_{p,-iz}$. So by (O3) the second derivatives of $E(s\re w_{p,z})$ and $E(s\im w_{p,z})$ at $s=0$ are both at least $c_0L^3$. Divided by $s^2$, the left side in (T) converges to the sum of these derivatives as $s\to0$. This sum is at least $\kappa V$, and (T) follows.

\subsection*{Conclusion}
The constants $R,n,B,\kappa,p_0$ do not depend on $L$. Let $c,C,p_1,a,b,\eps_1,m_0$ and $C_\delta,p_\delta$ be the constants that Theorem~\ref{thm:main} gives for them and $d=3$. Hypothesis (U) and the other statements in (i) are contained in (O2). So Theorem~\ref{thm:main} applies for every $L\ge4$, and $q_0=N_\Lambda$ because $\Omega$ has $N_\Lambda$ electrons. If (T) holds for all $L\ge4$ with $\tilde\kappa$ and $\tilde p_0$, Theorem~\ref{thm:main} also applies with these constants in place of $\kappa$ and $p_0$. This proves (i) and (ii). For (iii) let $L_q=4+|q|$. If $L\ge L_q$, then $0<|q|<2L$, so $q$ is not a multiple of $2L$, and (iii) follows from (O4) and (O2).\qed

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Both theorems have been proved in Lean~4 (version 4.35.0) with Mathlib.
\begin{itemize}
\item \texttt{ChargeMotion.lean} has about 5,070 lines. In it, \texttt{transverse\_motion} is Theorem~\ref{thm:main} without the stiffness bound, and \texttt{electron\_motion\_and\_gap} is Theorem~\ref{thm:model} without it.
\item \texttt{ChargeMotionSharp.lean} has 417 lines and imports the first file. In it, \texttt{sharp\_share} is the stiffness bound in Theorem~\ref{thm:main}. The theorem \texttt{electron\_sharp\_share} is the stiffness bound in Theorem~\ref{thm:model}(ii) for all $\tilde\kappa,\tilde p_0$ as there, and it says that such constants exist.
\item The statements are in the files with the same names in the folder \texttt{Challenge}.
\item The first file imports \texttt{ChargeGapMeissner.lean} and \texttt{ChargeGapResponse.lean}, which contain finished proofs about the electron model.
\end{itemize}
All four names are in the namespace \texttt{ChargeMotion}.
The files, at commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/764100aedcf70d97c98392778937420ad1ae028e}{\texttt{764100aedcf7}}, are available at
\begin{center}
\url{https://github.com/cozuya/coldharvest-lean-proofs}.
\end{center}
The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The facts (O1)--(O4) of Section~\ref{sec:model} are not assumed in Lean.

The formal statements have the same hypotheses and conclusions as the theorems here. They are written in coordinates. The Hilbert space is $\C^\iota$ with a finite index set $\iota$, and $E(A)$ is the infimum of the quadratic form of $H(A)$ over unit vectors. The unitary operators in (G) are given as the solution of the differential equation that defines $e^{isP_\varphi}$, and (G) is stated for $s\nabla\varphi$ with real $s$. The constants in Lean are only said to exist. The values given in the proofs here have not been formalized. The same is true for the remarks after the theorems, in particular for the remark on charges with a translation-invariant distribution.

The two proofs follow the same plan and differ in some steps. In Lean, Gr\"onwall's inequality is applied to the whole family of weighted sums $W_l$ at once. The interpolation kernel uses the exponents from $-2k$ to $2k$ in its second factor and gives the constant $20$ instead of $8$ in Lemma~\ref{lem:grid}(a). The wave $w_{p,Z(p)}$ is not normalized, and the degree $k$ is obtained by rounding up. In \texttt{ChargeMotion.lean} the comparison wave runs along one axis, with a nonzero coordinate of $p$ as its wave number, and gives a smaller fixed share. The turned wave of Lemma~\ref{lem:slow} is used only in \texttt{ChargeMotionSharp.lean}, for the stiffness bound, while here it gives all lower bounds in (ii). In the proof of (iv) the ranges of $l_1$ and $l_j$ are different. For the electron model, Lean uses $R=4$, $n=480$ (it also counts the terms (H2) of~\cite{Ozo27}, which are zero here) and $B=4+5.76\cdot10^{19}$, and it bounds the derivatives of the terms by means of their matrix elements.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond the cited literature was produced by AI systems, as follows.
\begin{itemize}
\item Chris Ozols asked GPT-6.3 Astra (OpenAI) to find the strongest next steps from earlier results of this project. It asked the question of this paper and, in the same session, found both theorems without the stiffness bound and wrote a first proof. This was after the response of the electron model to long transverse waves had been proved~\cite{Ozo27}.
\item GPT-6.2 Sol (OpenAI) and Claude Fable 5.2 (Anthropic) each checked that proof in separate sessions.
\item For \texttt{ChargeMotion.lean}, GPT-6.3 Astra wrote the formal statement and a detailed proof for it, GPT-6.2 Sol criticized the statement, and GPT-6.3 Astra wrote the Lean proof.
\item GPT-6.3 Astra, Claude Opus 5.6 (Anthropic) and Claude Fable 5.2 searched for earlier work on the results.
\item GPT-6.3 Astra, in ChatGPT, reviewed an earlier draft of this paper and suggested the stiffness bound and the turned wave. Claude Opus 5.6 wrote the detailed proof and \texttt{ChargeMotionSharp.lean} with its statement, and GPT-6.2 Sol criticized the statement.
\item Claude Opus 5.6 wrote the text of this paper. GPT-6.3 Astra and Claude Fable 5.2 checked the drafts, first without and then with the stiffness bound.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} or Theorem~\ref{thm:model} in searches through January 3, 2027, but those searches were not exhaustive. For the stiffness bound, which was added last, GPT-6.3 Astra and Claude Fable 5.2 made two further searches. Together these covered the web, preprint servers and, with some failed queries, the DataCite records, and they found no earlier statement of it. Its value $\frac12\rho_s|p|^2$ is known from the works cited after Theorem~\ref{thm:main}. The facts about the electron model that are listed in Section~\ref{sec:model} are from~\cite{Ozo27}. We could not open~\cite{SWZ93} and rely on the account in~\cite{Sca17}. Of~\cite{HM65} we have read only parts, of~\cite{DHM20} only the abstract, and of~\cite{Bai26} only the summary on its page. We could not open the paper of Wagner~\cite{Wag66} on long-wavelength excitations and broken symmetries, which may contain an informal version of a part of Theorem~\ref{thm:main}(ii). We would be glad to hear of any work that we missed.

\end{document}